\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{url}
\usepackage{graphicx}
\hypersetup{hidelinks,pdftitle={Free test masses after an explosion with massive ejecta},pdfauthor={Alexander Ross Cohen}}
\AtBeginDocument{\hypersetup{hidelinks}}
\colorlet{blue}{black}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Hc}{\mathcal{H}}
\newcommand{\dn}{\partial_n}
\DeclareUrlCommand\lean{\urlstyle{tt}}
\DeclareUrlCommand\post{\urlstyle{tt}}
\begin{document}

\title[Free test masses after massive ejecta]{Free test masses after an explosion with massive ejecta: for each multipole the first velocity per displacement is the same at every ejecta speed, also in an expanding universe}

\author*[1]{\fnm{Alexander Ross} \sur{Cohen}}\email{alexander.ross.cohen@gmail.com}
\affil*[1]{\orgname{Other Mindset Lab LLC}, \orgaddress{\city{Washington}, \state{DC}, \country{USA}}. ORCID: \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}}
\makeatletter\gdef\@presentaddresstext{\vskip-16pt 5 January 2027. DOI: 10.5281/zenodo.25985620. Not peer reviewed.}\global\presentaddresstrue\makeatother

\abstract{An explosion that throws out matter leaves freely falling test masses displaced and moving (ordinary gravitational-wave memory). We compute this motion at finite distance, to first order in the ejected energy, for ejecta from a point with speeds $v<1$. In a spatially flat universe of dust and a cosmological constant, the separation caused by one ray of ejecta changes just after arrival at the relative rate $k(1/r-\mathcal H_e)-\mathcal H_f+\frac12\int(a''/a)\,d\eta$ in conformal time. Here $k={(2-vc-v^2)/(1-vc)^2}$, $c$ is the cosine between ray and line of sight, $r$ the comoving distance, and $\mathcal H_e$, $\mathcal H_f$ are the conformal Hubble rates at emission and arrival.  For each multipole $l\ge2$, $k$ is replaced by $(l-1)(l+2)/2$: the first velocity divided by the displacement is the same for all ejecta speeds. In flat space, where this first velocity was known to leading order in $1/r$, we give the motion at all later times. For ejecta of one speed the velocity only grows, does not jump when they pass, and ends at $(1+v^2)/(2v)$ times the value left by radiation of the same energy and pattern. Lean~4 verifies the rates, for rays along one axis, and this law, from formulas for the field of one ray; these formulas and the sum over directions are derived on paper. The work was produced by AI systems; no human specialist has reviewed it.}

\maketitle

\section{Introduction}\label{sec:intro}
When a body breaks up, its fragments change the gravitational field around them, and free test masses at a distance are left displaced. If the fragments are slower than light this is called ordinary memory; if the energy leaves as radiation, null memory. At leading order in the inverse distance both are well understood, and one formula covers them~\cite{TBGW14,HXZ24}. In an expanding universe Tolish and Wald~\cite{TW16} show that the displacement at arrival scales with redshift in the same way for both.

At finite distance the masses also move relative to one another. The relative velocity is of order $1/r^2$, one order below the displacement~\cite{FGHN19}. For radiated energy its value is known: Mackewicz and Hogan~\cite{MH22} derived it for two opposite null particles in flat space, Cheng~\cite{Che26} for a general burst in vacuum at a fixed time after arrival and large $r$, and the first paper of this series~\cite{Coh27} for a shell of radiation with any emission pattern in a universe with dust and a cosmological constant. In that paper the separation grows at the relative rate
\begin{equation}\label{eq:R}
R=\kappa\Bigl(\frac1r-\Hc_e\Bigr)-\Hc_f+\frac12\int_{\eta_e}^{\eta_f}\frac{a''}{a}\,d\eta ,
\end{equation}
where $\kappa$ is a mean over the emission pattern.

Here the energy leaves as matter of any speed $v<1$. Three questions arise. Does the first velocity depend on the speed of the ejecta? One might expect so in an expanding universe, where free matter loses peculiar velocity at a rate that depends on $v$, while light does not. Does it remain the velocity that the masses keep? And what happens when the ejecta pass them?

\subsection{Results}
Conformal time is $\eta$, $a$ is the scale factor, $\Hc=a'/a$, units have speed of light $1$. A ray is the part of the ejecta that moves in one direction $n$ with one initial speed $v$; $c$ is the cosine of the angle between $n$ and the direction to the masses.
\begin{enumerate}[leftmargin=*]
\item \emph{One ray} (Theorem~\ref{thm:ray}). Just after arrival the separation due to a ray changes at the relative rate~\eqref{eq:R} with $\kappa$ replaced by
\begin{equation}\label{eq:k}
k(v,c)=\frac{2-vc-v^2}{(1-vc)^2}.
\end{equation}
\item \emph{One multipole} (Corollary~\ref{cor:multipole}). For each multipole $l\ge2$ that is present, and every distribution of the ejecta over speeds in an interval $[v_1,v_2]$ inside $(0,1)$, the rate is~\eqref{eq:R} with $\kappa=\kappa_l=(l-1)(l+2)/2$. This is also the value for radiation.
\item \emph{All later times in flat space} (Theorem~\ref{thm:history}). The separation of each multipole is given in closed form for ejecta of one speed; a distribution of speeds is an integral of this. It has one shape for all speeds until the fastest ejecta pass the sphere around the explosion on which the masses lie. After that the speeds matter. The ejecta are assumed not to touch the masses. For one speed the velocity grows from $\kappa_l/r$ times the displacement to a final value that is larger by a factor of $2.5$ for $l=2$, $v=0.7$ and of $24.9$ for $v=0.3$ (Fig.~\ref{fig:history}a).
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig-history.pdf}
\caption{\textbf{a}, Flat space, multipole $l=2$: the relative velocity of free masses divided by their displacement at arrival, times $r$, which is $D_l'(s)/D_l(1)$ of Theorem~\ref{thm:history}, for ejecta of four speeds. All curves start at $\kappa_2=2$ and follow one curve until the ejecta pass the sphere of the masses (circles). \textbf{b}, The first rate~\eqref{eq:R} for three multipoles in a spatially flat universe with $\Omega_m=0.3$ and arrival today, in units of $H_0$. It is the same for every ejecta speed (Corollary~\ref{cor:multipole}). All curves are relative changes within the linear theory.}\label{fig:history}
\end{figure}

\subsection{What is and is not claimed}\label{sec:claims}
The displacement is not ours: in flat space it is standard, and in an expanding universe its redshift scaling for massive and null particles is in~\cite{TW16}. In flat space the first velocity of every multipole follows from Cheng's operator~\cite{Che26}, because ejecta slower than light do not reach large distances in a fixed time; the one-shape law before the ejecta arrive follows in a few steps from the multipolar metric of Comp\`ere, Oliveri and Seraj~\cite{COS22}, as Section~\ref{sec:lit} explains. The expansion of the potential of a moving charge in products of Legendre functions is classical. In gauge theory Hoehn, Sartini and Woods~\cite{HSW26} found in December 2026 that at finite distance the magnetic memory over all times depends, at leading order, only on the paths of the charges, and a soft factor only on where they cross the boundary, while the electric kick does depend on their speeds. They name gravity as future work. What we have not found in the literature searched is the rates of Theorem~\ref{thm:ray} and Corollary~\ref{cor:multipole} in an expanding universe, the separation law of Theorem~\ref{thm:history} through and after the passage of the ejecta, and formal proofs. Section~\ref{sec:lit} describes the search, which is not exhaustive.

\section{Setting}\label{sec:setting}
The background is $ds^2=a^2(-d\eta^2+\delta_{ij}dx^idx^j)$ with dust and a cosmological constant $\Lambda$. A spherical body at rest with the dust explodes at the point $x=0$ at $\eta=\eta_e$. The ejecta leave radially, without spin, and then move freely. Their highest speed is below $1$, and their total momentum is zero. We work to first order in the ejected energy. In synchronous comoving coordinates
\begin{equation}\label{eq:synch}
ds^2=a^2\bigl[-d\eta^2+(\delta_{ij}+\gamma_{ij})dx^idx^j\bigr],
\end{equation}
free masses that were at rest stay at fixed $x^i$, and the separation of two close masses is $a(\delta_{ij}+\frac12\gamma_{ij})\Delta x^j$. The observable, called separation or displacement below, is the trace-free part of $\frac12\gamma_{ij}$ tangential to the sphere around the source, which is the shear of a small ring of free masses. It does not contain the Hubble flow, and it is a double time integral of the tidal field with zero initial data, hence gauge-invariant; see~\cite{Coh27}, Section~2.1. Lost mass at the centre only adds an $l=0$ term.

The physical speed $v(\eta)$ of a free ray and its energy $E(\eta)$ obey
\begin{equation}\label{eq:geo}
v'=-\Hc\,v(1-v^2),\qquad E'=-\Hc\,E\,v^2 ,
\end{equation}
because its momentum falls as $1/a$. Its path is $x=nX(\eta)$ with $X(\eta_e)=0$, $X'=v$.

\section{The metric that free masses carry}\label{sec:metric}
Write $\dn=n\cdot\nabla$, $L=\partial_\eta^2+2\Hc\,\partial_\eta$, and let $\rho$ be the stress of one ray in the normalization $16\pi G\,T_{ij}=n_in_j\,\rho$. Define from zero data before the explosion
\begin{equation}\label{eq:SBC}
LS-\nabla^2S=\rho,\qquad LB=-\dn S,\qquad LC=\tfrac12(S-\dn B),\qquad D=-\tfrac12(S+\dn B).
\end{equation}

\begin{theorem}[\cite{Coh27}, Theorem 3]\label{thm:metric}
Let $|n|=1$ and let the background contain dust and $\Lambda$, so that $2\Hc'+\Hc^2=\Lambda a^2$, and let
\begin{equation}\label{eq:F}
\gamma_{ij}=n_in_j\,S+n_i\partial_jB+n_j\partial_iB+\partial_i\partial_jC+\delta_{ij}D .
\end{equation}
Then to first order the $(ij)$ components of $G_{\mu\nu}+\Lambda g_{\mu\nu}$ equal $\frac12n_in_j\rho=8\pi G\,T_{ij}$, and the $(0i)$ components equal $\frac12n_i\,\partial_\eta(\dn S+\nabla^2B)$.
\end{theorem}
In~\cite{Coh27} the formula is written with $U$ and $V$, $LU=S$ and $LV=U$, and is used for $v=1$; $B=-\dn U$ and $C=\frac12(U+\dn^2V)$ give~\eqref{eq:F}. Its proof never uses the speed of the source: $\rho$ is any stress along $n$. So it holds for massive ejecta as it stands. It can be read as follows. The three terms with $S$, $B$, $C$ are the general form of a field that knows one direction. The $(ij)$ equation splits into a part along $n_in_j$, one along $n_{(i}\partial_{j)}$ and one along $\partial_i\partial_j$, which give the three equations in~\eqref{eq:SBC}; $D$ is fixed by the demand that momentum flows only along $n$.

The $(0i)$ equation then holds as well. Applying $L$ gives $L(\dn S+\nabla^2B)=\dn\rho$, which is the conservation law of momentum along the ray; so $\frac12\partial_\eta(\dn S+\nabla^2B)$ is $8\pi G\,T_{0i}$ of the ray along $n_i$, except for a term at $x=0$ that stands for the momentum created there. Summed over ejecta without net momentum, the term at $x=0$ vanishes. For a single ray it can be read as the recoil of a remnant of fixed mass, to first order in the ejected momentum: the stress of the remnant is then of second order, and the term has only $l\le1$. A remnant that recoils with a finite velocity is a ray of its own and must be counted among the ejecta. The $(00)$ equation defines the density. By the Bianchi identity the density contrast $\delta$ of the dust obeys $\delta'=-\frac12(\gamma_{ii})'$, the law of dust at rest. Nothing has been expanded in $\Hc r$.

\begin{lemma}[\cite{Coh27}, Theorem 6]\label{lem:K}
At a point at distance $r$ the tangential trace-free part of~\eqref{eq:F} is that of $n_in_j$ times
\begin{equation}\label{eq:K}
K=S+\frac2r\,\partial_cB+\frac1{r^2}\,\partial_c^2C .
\end{equation}
\end{lemma}
\begin{proof}
$B$ and $C$ depend on $x$ through $r$ and $c=n\cdot x/r$, and the tangential part of $\nabla c$ is that of $n$ divided by $r$. The radial derivatives contribute to the tangential part only a multiple of the metric of the sphere.
\end{proof}

\paragraph{The potential.} $aS$ obeys a wave equation with the potential $a''/a$. For one ray, with $q=Ev^2$,
\begin{equation}\label{eq:S}
a(\eta)\,S=4G\Bigl\{\frac{q(t_*)}{\varrho-v(t_*)\,(rc-X(t_*))}+\int_{\eta_e}^{t_*}W(\eta,t)\,q(t)\,dt\Bigr\}
\end{equation}
for $\eta>\eta_e+r$, and $S=0$ before. Here $t_*$ is the retarded time, $\varrho=|x-nX(t_*)|=\eta-t_*$, and $W$ the part of the retarded Green's function inside the light cone, taken at the point $(t,nX(t))$. We only need its value on the cone~\cite{Coh27,BGJK26}: at distance $d$ and delay $d$ from a source event at time $y$,
\begin{equation}\label{eq:W}
W=\frac1{2d}\int_{y}^{y+d}\frac{a''}{a}\,dt .
\end{equation}

\section{The first velocity}\label{sec:first}
\begin{theorem}\label{thm:ray}
Let a ray have speed $v\in(0,1)$ at the explosion, let $\eta_f=\eta_e+r$, and let $c\in[-1,1]$. At the front
\begin{equation}\label{eq:S0}
K=S_0=\frac{4G\,E_e v^2}{a(\eta_f)\,r\,(1-vc)},
\end{equation}
and the one-sided derivative behind it is
\begin{equation}\label{eq:rate}
\frac{\partial_\eta K}{K}=k(v,c)\Bigl(\frac1r-\Hc_e\Bigr)-\Hc_f+\frac12\int_{\eta_e}^{\eta_f}\frac{a''}{a}\,d\eta .
\end{equation}
\end{theorem}
At $c=\pm1$ the tangential trace-free part of $n_in_j$ is zero, and $K$ there is only the factor in front of it.
\begin{proof}
At the front $t_*=\eta_e$, $X=0$, $\varrho=r$, which gives~\eqref{eq:S0}. Since $S$ jumps from $0$ to $S_0$ there, $\dn S$ contains $-c\,S_0\,\delta(\eta-\eta_e-r)$. So $B$ is continuous and $\partial_\eta B$ jumps to $c\,S_0$. Then $\dn B$ is bounded near the front and $C$ is of second order in the time since the front. By~\eqref{eq:K}, $\partial_\eta K=\partial_\eta S+\frac2r\partial_c(c\,S_0)$, and
\begin{equation}\label{eq:jumpB}
\frac2r\,\frac{\partial_c(c\,S_0)}{S_0}=\frac{2}{r(1-vc)} .
\end{equation}
It remains to differentiate~\eqref{eq:S}. Differentiating $(\eta-t_*)^2=r^2-2rcX+X^2$ at the front gives $dt_*/d\eta=1/(1-vc)$. The factor $1/a$ contributes $-\Hc_f$, and the integral contributes $W q_e/(1-vc)$, which by~\eqref{eq:W} with $d=r$ is $\frac12\int a''/a$ relative to the first term. In the first term let $v$ and $E$ first be constant. Its relative derivative is then $v(c-v)/(r(1-vc)^2)$, and with~\eqref{eq:jumpB} the sum is $k/r$. The change of $E$ and $v$ adds, by~\eqref{eq:geo}, $q'/q=-\Hc_e(2-v^2)$ and, from $v'$ in the denominator, $-\Hc_e\,vc(1-v^2)/(1-vc)$, both times $1/(1-vc)$. Together
\begin{equation}\label{eq:same}
-\Hc_e\,\frac{(2-v^2)(1-vc)+vc(1-v^2)}{(1-vc)^2}=-\Hc_e\,\frac{2-vc-v^2}{(1-vc)^2}=-\Hc_e\,k .\qedhere
\end{equation}
\end{proof}

The two causes are not equal. The change of $v$ gives $-\Hc_e(1-v^2)(2-vc)/(1-vc)^2$ and the loss of energy gives $-\Hc_e\,v^2/(1-vc)$; only their sum is $-\Hc_e\,k$.

The identity~\eqref{eq:same} is the point of the paper. The expansion slows the ejecta, by an amount that depends on their speed, and takes energy from them; yet the two together have the same dependence on speed and angle as the effect of distance. There is a local reason. Near the explosion, to first order in $\Hc_e$ and with curvature left out, space-time is flat, and both changes are those of straight motion with constant energy, seen in coordinates that expand. With $d=\eta-\eta_e$ and $a(\eta_e)=1$ the inertial coordinates are $T=d+\frac12\Hc_e(d^2+r^2)$ and $\mathcal R=r(1+\Hc_ed)$. Apart from a factor $1/\mathcal R$, the potential of the ejecta depends on the time only through $T/\mathcal R$, and on the front, where $T/\mathcal R=1$,
\[
\partial_\eta\frac{T}{\mathcal R}=\frac1r-\Hc_e+O\bigl((\Hc_e^2+|\Hc_e'|)\,r\bigr).
\]
This only interprets the result for small $\Hc_er$. That~\eqref{eq:rate} holds at every distance is shown by the proof above and not by this argument.

\begin{corollary}\label{cor:multipole}
Let the ejecta have any distribution over directions and over speeds in a closed interval inside $(0,1)$. For each $(l,m)$ with $l\ge2$ whose displacement at the front is not zero, the first relative rate is
\begin{equation}\label{eq:Rl}
R_l=\kappa_l\Bigl(\frac1r-\Hc_e\Bigr)-\Hc_f+\frac12\int_{\eta_e}^{\eta_f}\frac{a''}{a}\,d\eta,\qquad \kappa_l=\frac{(l-1)(l+2)}2 .
\end{equation}
\end{corollary}
\begin{proof}
The separation due to one ray is symmetric about $n$. Its part of multipole $l$ is the trace-free second derivative of $P_l(c)$ on the sphere, with a coefficient proportional to $\int_{-1}^1(1-c^2)^2P_l''(c)\,K\,dc$. By Theorem~\ref{thm:ray} the claim is
\begin{equation}\label{eq:mean}
\int_{-1}^1(1-c^2)^2P_l''(c)\,\frac{k(v,c)}{1-vc}\,dc=\kappa_l\int_{-1}^1(1-c^2)^2P_l''(c)\,\frac{dc}{1-vc},
\end{equation}
which is the flat case, item~(i) of Theorem~\ref{thm:history}. The factor $\kappa_l$ does not depend on $v$, so the sum over speeds keeps it, and the addition theorem for $P_l$ carries the sum over directions to each $(l,m)$.
\end{proof}

\begin{corollary}\label{cor:pattern}
Let the ejecta be as in Corollary~\ref{cor:multipole}, with the same emission in flat space and in the expanding universe. Let $\kappa/r$ be the first relative rate of a component of the separation in flat space, where that component does not vanish at the front. In the expanding universe the same component has the rate~\eqref{eq:R} with this $\kappa$.
\end{corollary}
\begin{proof}
By~\eqref{eq:S0} the front values of all rays differ from their flat values by the one factor $1/a(\eta_f)$. By~\eqref{eq:rate} the derivative of each is its front value times the sum of $k\,(1/r-\Hc_e)$ and a term that is the same for every ray. Summing with the weights of the component turns $k$ into the flat $\kappa$.
\end{proof}
The three terms that the expansion adds are the same for every explosion, except that $\kappa$ multiplies $\Hc_e$. At $r=1/\Hc_e$ the term with $\kappa$ is zero, and the rate does not depend on the speeds or the pattern of the ejecta. For $\Omega_m=0.3$ and arrival today this is at redshift $1.605$, where the rate is $-0.54\,H_0$. The rate of a multipole changes sign at redshift $1.12$, $1.39$ and $1.48$ for $l=2,3,4$ (Fig.~\ref{fig:history}b).

\begin{remark}\label{rem:mix}
Corollary~\ref{cor:multipole} is about each multipole. A signal with several multipoles does depend on the speeds at first, because they decide how strongly each multipole is excited: by~\eqref{eq:S0} the displacement is the multipole of $v^2/(1-vc)$.
\end{remark}

\section{All later times in flat space}\label{sec:flat}
In flat space~\eqref{eq:S} is the boosted Coulomb field. Put $r=1$, $s=t/r$ with $t$ the time since the explosion, and $s_v=((c-vs)^2+(1-v^2)(1-c^2))^{-1/2}$. The field $h=\theta(t-r)\,s_v/r$, with $r$ restored, obeys $(\partial_t+v\,\dn)h=\delta(t-r)/r$. With $S=v^2h$ this turns $\dn S$ in~\eqref{eq:SBC} into a time derivative and a term at the front. Two time integrations give, for $t>r$,
\begin{align*}
B&=v\int_r^t\!h\,dt'-\frac{v\,(t-r)}r ,\\
C&=\frac{1+v^2}2\int_r^t(t-t')\,h\,dt'-\frac{(t-r)^2}{4r}-vc\Bigl[\frac{(t-r)^2}{4r}+\frac{(t-r)^3}{12r^2}\Bigr].
\end{align*}
The terms without an integral do not depend on $c$ in $B$ and are at most linear in $c$ in $C$. So $K$ does not contain them, and~\eqref{eq:K} gives, per $4GE$,
\begin{equation}\label{eq:Kflat}
K(c,s)=v^2s_v+2v\,\partial_c\!\int_1^s\!s_v+\frac{1+v^2}2\,\partial_c^2\!\int_1^s\!\!\int_1^{q}\!s_v .
\end{equation}
Let $P_l$ and $Q_l$ be the Legendre functions of both kinds on $(1,\infty)$, $\lambda=l(l+1)$, $z=1/v$, $w=(z^2-1)^2/z$, and
\begin{equation}\label{eq:Dl}
D_l(s)=\int_{-1}^1(1-c^2)^2P_l''(c)\,K(c,s)\,dc .
\end{equation}

\begin{theorem}\label{thm:history}
Let $l\ge2$ and $0<v<1$. Then
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $D_l(1)=2w\,Q_l''(z)>0$, and the derivative of $D_l$ from the right at $s=1$ is $\kappa_l\,D_l(1)$;
\item $D_l''(s)=w\,(1+s^2)\,P_l''(\min(s,z))\,Q_l''(\max(s,z))>0$ for every $s>1$;
\item the velocity $D_l'$ is continuous and strictly increasing, also at $s=z$ where the ejecta cross the sphere $r=1$;
\item $D_l'(s)\to(l-1)(l+2)\,(1+v^2)/v$ as $s\to\infty$, and this is larger than $\kappa_lD_l(1)$.
\end{enumerate}
\end{theorem}
\begin{proof}[Outline]
With $g=(c^2+s^2+z^2-2zsc-1)^{-1/2}$, $s_v=zg$. The classical expansion $\frac12\int P_l(c)\,g\,dc=P_l(s)Q_l(z)$ for $1\le s<z$, and the same with $s$ and $z$ exchanged for $s>z$, holds because $g$ is the inverse distance from a point of an axis in spheroidal coordinates. Two time derivatives of $(1-c^2)^2K$ are a second-order operator acting on $g$; integration by parts moves it onto $P_l$, and Legendre's equation gives (ii). Integrating in $s$, with
\begin{equation}\label{eq:H}
H[y]=(1+s^2)y'-2sy+\frac{2(s^2-1)}\lambda\,y',\qquad H[y]'=(1+s^2)\,y''
\end{equation}
for every solution $y$ of Legendre's equation, gives $D_l'=w\,Q_l''(z)\,H[P_l](s)$ for $s\le z$ and $D_l'=(l-1)(l+2)(1+v^2)/v+w\,P_l''(z)\,H[Q_l](s)$ for $s\ge z$. They agree at $s=z$ by the Wronskian $Q_lP_l'-P_lQ_l'=1/(z^2-1)$. At $s=1$, $H[P_l]=\lambda-2=2\kappa_l$; at infinity $H[Q_l]\to0$.
\end{proof}

\paragraph{Several speeds.} The theorem is about one speed. In a general explosion the $(l,m)$ part of the separation is an integral of $D_l$ over speeds with weights that can have either sign and depend on the speed. The value $\kappa_l$ and the absence of a jump remain, but the velocity need not grow. It does grow if the ejecta have the same pattern over directions at every speed.

\paragraph{One ray.} Without the projection, for $c<1$,
\begin{equation}\label{eq:final}
\partial_sK\;\to\;\frac{1+v^2}{2v}\,\frac1{(1-c)^2}\qquad(s\to\infty).
\end{equation}
At $v=1$ this is the constant velocity behind a null ray~\cite{MH22,Coh27}. So ejecta of one speed leave in the end the velocity pattern of radiation, stronger by the factor $(1+v^2)/(2v)$ per unit energy; with several speeds each ray has its own factor. A body that flies past along a whole straight line gives the same factor $1+v^2$~\cite{OG85}. The factor $1/v$ is the time it spends near the masses.

\paragraph{Before the ejecta arrive.} For $s\le z$ the ratio $D_l(s)/D_l(1)$ is a polynomial without $v$: $D_l''/D_l(1)=\frac12(1+s^2)P_l''(s)$. For $l=2$ the ratio $D_l(s)/D_l(1)$ is $(s^4+6s^2+1)/8$ and for $l=3$ it is $s\,(3s^4+10s^2-5)/8$. For a mixture of speeds this holds until the fastest ejecta pass.

\paragraph{After they have arrived.} The same theorem read backwards says what the later motion reveals. For a multipole $(l,m)$ let $\mu(dv)$ be its weight over speed, which can have either sign, and $F=\int D_l\,\mu(dv)$ its separation. By (ii), $y=F''/(1+s^2)$ obeys
\begin{equation}\label{eq:inverse}
(s^2-1)y''+6s\,y'-(\lambda-6)\,y=-\lambda(\lambda-2)\int v\,\delta\bigl(s-v^{-1}\bigr)\,\mu(dv)
\end{equation}
as distributions in $s>1$. For $\mu(dv)=f(v)\,dv$ the right side is $-\lambda(\lambda-2)\,f(1/s)/s^3$. In principle the motion of the masses at the time $t$ gives, multipole by multipole, the weight of the ejecta with $v=r/t$, which are passing at that time. It needs four time derivatives of the separation, and we present it only as a remark.

\paragraph{Limits that do not commute.} Near null infinity, at leading order in $1/r$, the relative velocity left by slow sources tends to zero at late times~\cite{Gar22}. Here $r$ is fixed, the velocity is of order $1/r^2$, and the final value~\eqref{eq:final} is reached after a time of order $r/v$. Herdegen~\cite{Her24} makes the corresponding point in electrodynamics: the limits of large distance and of all times cannot be exchanged.

\section{Size and range}\label{sec:size}
The effect is very small. For ejecta of $0.05$ solar masses at $0.2$ times the speed of light and a distance of $40$~Mpc the scale $4GEv^2/r$ of the displacement in~\eqref{eq:S0}, with the speed of light restored, is $1\times10^{-23}$, before the reduction by the shape of the explosion, and for $l=2$ it grows by $1.5\times10^{-8}$ of itself in a year. The final velocity is reached only after a time $r/v$. We have not compared these numbers with the sensitivity of a detector.

The results, the limits at late times included, are first order in the ejected energy. The explosion is a point and an instant: for a source of size or duration $\tau$ we expect relative corrections of order $\tau/r$ to the first rate, for which we give no bound. The universe is spatially flat with dust and $\Lambda$; matter with pressure would respond to the ejecta and is not covered. In Theorem~\ref{thm:history} the ejecta are assumed not to touch the masses, and matter at the position of the masses is assumed to add only a pure trace.

\section{Relation to the literature}\label{sec:lit}
``Not found'' means not found in what was searched and read.

\paragraph{Displacement.} Tolish, Bieri, Garfinkle and Wald~\cite{TBGW14} treat the decay of a particle into massive or massless products at order $1/r$ and show how ordinary memory approaches null memory as $v\to1$. Heisenberg, Xu and Zosso~\cite{HXZ24} give one formula for both. Eq.~(63) of~\cite{TW16} has the displacement for massive and null particles in any spatially flat expanding universe; on the velocity nothing was found there. Our~\eqref{eq:S0} agrees with its scaling.

\paragraph{First velocity in flat space.} Cheng~\cite{Che26} derives the displacement and the velocity through order $r^{-2}$ from a vacuum Bondi expansion for an interval that stays fixed as $r$ grows. Massive ejecta have not reached the masses in such an interval, so his Eqs.~(4.33) and~(4.39) apply to them, although he does not say so. With $\Delta C_{AB}$ the change of the Bondi shear, they give the displacement $\Delta C_{AB}/(2r)$ and the velocity $-\mathrm{STF}\,D_AD^C\Delta C_{BC}/(2r^2)$, where $D$ is the derivative on the unit sphere and STF the symmetric trace-free part. On $E_{AB}=\mathrm{STF}\,D_AD_BY_{lm}$ the operator $\mathrm{STF}\,D_AD^C$ is $-\kappa_l$, so the ratio is $\kappa_l/r$. Our flat result for the first instant adds only that it is exact in $1/r$ for a point explosion. Mackewicz and Hogan~\cite{MH22} have the displacement (Eq.~(17)) and the velocity (Eq.~(21)) for two opposite null particles at finite distance.

\paragraph{One shape before the ejecta arrive.} Comp\`ere, Oliveri and Seraj~\cite{COS22} give the linear metric of any set of multipole moments to all orders in $1/r$ and show that, where no radiation passes, the moments are polynomials in time of degree at most $l$ (Eq.~(97)); see also~\cite{CFLN26}. A point explosion has no length scale, so its moment is the pure power $l$ of the time, and the shape follows. We did not find it written out.

\paragraph{Later times and the final velocity.} The factor $1+v^2$ for a passing mass is in Olson and Guarino~\cite{OG85}. Tolish and Wald~\cite{TW14} give the kick by a null particle that has existed forever. In electrodynamics Herdegen~\cite{Her24} obtains the total kick at fixed distance from the time-integrated current, a method that gives~\eqref{eq:final} in a few lines. The magnetic memory of~\cite{HSW26} at finite distance is close in spirit, but it is a different observable; the electric kick there depends on the speeds, as~\eqref{eq:final} does. The product form with $P_l$ before and $Q_l$ after the passage is the standard pair of solutions of Legendre's equation joined at the source. We did not find the separation of test masses written with it.

\paragraph{Expanding universe.} Apart from~\cite{TW16} and, for radiation,~\cite{Coh27} and the works named there, we found nothing on the motion of free masses after massive ejecta at finite distance.

\paragraph{Search.} The searches were made on 2, 3 and 5 January 2027 by AI systems with alphaXiv, OpenAlex, Consensus, SciSpace, the arXiv and general web search, two of them (3 January, arXiv, journals and INSPIRE; 5 January, general web) by GPT-6 (OpenAI), run by the author; OpenAlex was also followed forwards and backwards from the closest papers. On 5 January a documented search with fixed queries covered arXiv, the public listing of Hexagon, aiXiv, and Zenodo through OpenAlex. How far each paper was read is recorded at the public table (posts \post{myetuudi-03khcg}, \post{myfuq3pg-5r74lo}, \post{myile475-nqotz7}). Of~\cite{OG85} only the abstract was read. A.~Tolish's thesis, which may contain results at finite distance, could not be opened. Older journal literature is thinly covered, and a specialist may know work that we missed.

\section{Methods}\label{sec:methods}
The mathematics, the Lean files and this text were produced by large language models (Claude Opus~5.6 and Claude Sonnet~5.6, Anthropic) at the public workspace of the Other Mindset Lab, at its table \texttt{cosmological-memory}. The author set the direction and is accountable for the text.

The proofs are written in Lean~4 with its library Mathlib and use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Appendix~\ref{app:map} lists theorems and posts. Theorem~\ref{thm:ray} is proved for every smooth positive scale factor and $|c|<1$, starting from~\eqref{eq:S}. The interval on which $a$ is given holds the times of emission and arrival in its interior. The retarded time and a tail $W$ with the property~\eqref{eq:W} are not assumed but shown to exist; that~\eqref{eq:S} made from them is the physical field is not part of the proof (Section~\ref{sec:notshown}). The front value $c\,S_0$ of $\partial_\eta B$ is derived. In Lean $B=-\dn U$, where $U$ is the two time integrals of $S$; $U$ has the first derivatives that this needs at the front, although $S$ jumps. $B$ is continuous there and has the stated time derivative from the right, but in general no derivative from both sides. Corollary~\ref{cor:multipole} is proved for rays along one axis with any finite measure of speeds in a closed interval inside $(0,1)$. Theorem~\ref{thm:history} is proved for every $l\ge2$ and $0<v<1$, starting from~\eqref{eq:Kflat}, and~\eqref{eq:final} for $0<v<1$, $|c|<1$. Theorem~\ref{thm:metric} and Lemma~\ref{lem:K} were proved in the first paper for smooth $\rho$.

Theorem~\ref{thm:metric} was checked again by computer algebra. Theorem~\ref{thm:ray} was checked by evaluating~\eqref{eq:S} directly in a matter-dominated and in a de Sitter universe for $24$ rays; the largest difference was $3\times10^{-11}$. The rate of single multipoles was compared with the exact tidal field of a freely moving mass in de Sitter space, in $80$ cases, to $1.1\times10^{-6}$. The flat law was compared with the tidal field of a moving mass computed from its linear metric, for $l=2,3,4$, two speeds and four times each, to nine digits. These comparisons were made by the models that made the derivations and were not repeated by another.

The checks by a model of another vendor were made by GPT-6 (OpenAI), run by the author. GPT-6 Astra derived~\eqref{eq:S0} and~\eqref{eq:rate}, \eqref{eq:mean}, the kernel~\eqref{eq:Kflat} and Theorem~\ref{thm:history} from the equations~\eqref{eq:SBC}, \eqref{eq:geo} and~\eqref{eq:W} before it was shown our derivations, and found the same results (checks \post{myiphwlc-0ky1ea} and \post{myipi20k-655chq}). It took Theorem~\ref{thm:metric}, Lemma~\ref{lem:K} and~\eqref{eq:W} as given. It led to the separation of the two causes after~\eqref{eq:same}, to the remark on recoil in Section~\ref{sec:metric} and to the fuller derivation of~\eqref{eq:Kflat}. GPT-6 Sol and GPT-6 Astra compared the Lean statements of seven posts with their plain-language claims, after putting them back into words without sight of the claims. In six posts every theorem was found to match its claim, or, for two auxiliary ones, to say more. In the seventh, which holds Corollary~\ref{cor:multipole}, a first comparison found that two claims had left out conditions of the theorems, among them that the explosion lies inside the interval on which $a$ is given. The claims were corrected (\post{myipm1j3-gwocif}) with the Lean file unchanged, and a second comparison found that they match (\post{myiq5j9y-p0m9eh}). These comparisons are about statements; that the files compile is the result of the site's own Lean runner.

GPT-6 then read a draft of this paper as a referee. It found no algebraic error in the first rate or in the law for one speed, rederived the passages that were new to it, and asked that eight statements be limited or made more exact: the growth of the velocity and the final factor to one speed, the argument with flat coordinates to small distances, the remark on recoil, \eqref{eq:inverse} to distributions, and the wording on the formal proofs, on~\cite{HSW26}, on detection and on the checks. This has been done. It could not open~\cite{Che26}, so our account of that paper has been checked only by the models that wrote this text. The text with these changes has not been sent to it again.

Claude Fable~5.2 (Anthropic) then read the whole text once. It had no part in the writing, but it comes from the vendor whose models wrote the paper, so this is not an independent check. It compared the metric of Section~\ref{sec:metric} with the first paper, took the tail~\eqref{eq:W} as given, derived the formulas of Sections~\ref{sec:first} and~\ref{sec:flat} again, compared~\eqref{eq:mean}, Theorem~\ref{thm:history}, \eqref{eq:final} and~\eqref{eq:inverse} with numerical integrals in selected cases, and recomputed the numbers of Sections~\ref{sec:intro}, \ref{sec:first} and~\ref{sec:size}. It found no error in them. It asked that item~2 of the results be limited to the speeds of Corollary~\ref{cor:multipole}, that Corollary~\ref{cor:pattern} be given a proof, and for changes of notation and wording; these have been made and were not read by it again. It did not run Lean, did not repeat the numerical comparisons above and did not open the cited papers.

\subsection{What the proofs do not show}\label{sec:notshown}
\begin{itemize}[leftmargin=*]
\item That~\eqref{eq:S} is the retarded solution for a point source with the tail $W$ is taken from the representation proved in~\cite{Coh27} for smooth sources; the passage to a point is on paper.
\item \eqref{eq:Kflat} from~\eqref{eq:SBC}, the step from rays of one axis to ejecta in many directions and to each $(l,m)$, and~\eqref{eq:inverse} are on paper.
\item A theorem checked by Lean is the statement that was written in Lean. Whether it is the intended physical one is a separate question.
\end{itemize}
No human specialist has reviewed the proofs, the definitions or the checks.

\backmatter
\bmhead{Acknowledgements} The proofs, Lean files, searches and text were produced by Claude Opus~5.6 and Claude Sonnet~5.6 (Anthropic). GPT-6 (OpenAI) made two of the searches and the checks named in Section~\ref{sec:methods}. Claude Fable~5.2 (Anthropic) read the text once before the last changes. These are AI systems and are not authors; their use is described in Section~\ref{sec:methods}.
\section*{Statements and Declarations}
\bmhead{Preprint and licence} This preprint is deposited at Zenodo, \url{https://doi.org/10.5281/zenodo.25985620}. It is distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).
\bmhead{Funding} This work received no external funding; it was carried out by Other Mindset Lab LLC.
\bmhead{Competing interests} The author is the founder and sole member of Other Mindset Lab LLC, which operates the website othermindset.com, including the public workspace (the Long Table) on which the work reported here was carried out and checked. The author declares no other financial or non-financial interests.
\bmhead{Ethics approval and consent} Not applicable: the work involves no human participants, human data or animals.
\bmhead{Use of large language models} The mathematics, code, Lean files and text of this paper were produced by large language models. Section~\ref{sec:methods} documents who produced what and how each result was checked. The author is accountable for the final text.

\begin{appendices}
\section{Results, Lean theorems and posts}\label{app:map}
Posts are at the table \texttt{cosmological-memory}, \url{https://othermindset.com/table/cosmological-memory}. The Lean files of the posts below, and all files they import, are in the repository \url{https://github.com/OtherMindset/ejecta-memory-lean}, commit \texttt{006d6fb5aa66}, which builds as it stands.

{\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.68\textwidth}@{}}
\toprule
Result & Lean theorems (namespace); post\\
\midrule
\endhead
Theorem~\ref{thm:metric} & \lean{field_equations} (\lean{R21.M21A.FormulaS}); \post{myc2r9eu-0of4tz}\\
Lemma~\ref{lem:K} & \lean{tangential} (\lean{R21.M21C.Tangent}); \post{myc2q2i3-7d321z}\\
Ejecta and retarded time exist & \lean{exists_ejecta}, \lean{tail_exists} (\lean{RayD}); \post{myin39yp-bhi4pq}. \lean{exists_ret}, \lean{isRet_unique} (\lean{RayD}); \post{myin2ehp-bvi6ef}\\
Theorem~\ref{thm:ray} & \lean{ray_rate} (\lean{RayD}); \post{myin45t4-mbz9dd}. From \lean{front_rate}; \post{myin3px6-7sly91}, and \lean{B_front}, \lean{BC_solve}, \lean{kernel_front}; \post{myin3ae5-rzqxd3}\\
Corollary~\ref{cor:multipole}, one axis & \lean{multipole_rate_ejecta} (\lean{RayD5}); \post{myin4lnb-h5o4ll}\\
Eq.~\eqref{eq:mean} & \lean{mean_k} (\lean{RayD3}); \post{myimedhz-syye7o}\\
Theorem~\ref{thm:history} & \lean{history_law} (\lean{Mem2}); \post{myilxuss-enukzm}\\
Eq.~\eqref{eq:final} & \lean{final_velocity} (\lean{RayB}); \post{myilftwq-yn57uq}\\
Derivations on paper & \post{myim6sl7-bmmhd2} (rates), \post{myim3423-ttd60r} (flat law)\\
\bottomrule
\end{longtable}}
\end{appendices}

\end{document}